\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\definecolor{pluscol}{HTML}{184D63}
\definecolor{minuscol}{HTML}{B4552D}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage{booktabs,array}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Spin correlations of the critical XXZ chain in imaginary time},pdfauthor={Yan Ru Pei},pdfkeywords={XXZ chain, Heisenberg chain, imaginary time, spin correlations, six-vertex model, transfer matrix, reflection positivity, compactified free boson}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\GG}{\mathsf G}

\newcommand{\Tq}{\mathsf T}
\newcommand{\norm}{\mathsf N}
\newcommand{\Rc}{\check R}
\newcommand{\zpl}{\zeta_{\mathrm{pl}}}
\newcommand{\ab}{\mathbf a}
\newcommand{\eb}{\mathbf e}
\newcommand{\Sb}{\mathbf S}
\newcommand{\nrm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}
\newtheorem{mcor}{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\bfseries Spin correlations of the critical XXZ chain\\in imaginary time}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25620613}{doi:10.5281/zenodo.25620613}}
\begin{document}
\maketitle

\begin{abstract}
We consider the ground state of the spin-\(\frac12\) XXZ chain with a fixed anisotropy \(\frac12\le\Delta'\le1\), which includes the isotropic Heisenberg antiferromagnet. We prove that the correlations of any number of spin flips \(S^\pm\) at different imaginary times converge when all distances and times grow like \(R\) and each flip is multiplied by the sign \((-1)^x\) of its site and divided by \(t(R)^{1/2}\), where \(t(r)=(-1)^r\langle S^+_0S^-_r\rangle\). The limit is the product of powers of the distances between the points \(x+\ii v\tau\) that the free boson predicts, with the velocity \(v=\pi\sin\lambda/(2\lambda)\), \(\Delta'=\cos\lambda\). For \(\Delta'<1\) the operators \(S^z\) may also occur, if their number at intermediate times is not too large (at most nine at \(\Delta'=\frac12\)). It follows that the spectral measure of one spin flip satisfies \(\mu([0,E])\sim v^{-1/(2K)}\,t(1/E)/\Gamma(1+\frac1{2K})\) as \(E\to0\), with \(K=\pi/(2\pi-2\lambda)\). The proof compares the Hamiltonian with the row matrix of the six-vertex model with weights \(a=b\), for which the limits of the correlations are known from our earlier papers. Two facts make this possible. For every even length the ground state gives the norm of the row matrix \(T(u)\) at every complex spectral parameter \(u\) of the closed physical strip. And if the length tends to infinity, the excitation energy \(\varepsilon\) and the number \(D=-\log|\Lambda/\Lambda_0|\) of the row matrix with \(a=b\) satisfy \(v\tanh D\le\varepsilon\le vD\) in the limit. The comparison does not use the Bethe ansatz. The known limits at \(a=b\) are taken from preprints that have not been refereed.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The chain}\label{ssec:chain}

For even \(N\) let
\begin{equation}\label{eq:H}
 H_N=\sum_{j\in\Z/N\Z}\bigl(S^x_jS^x_{j+1}+S^y_jS^y_{j+1}+\Delta'S^z_jS^z_{j+1}\bigr),\qquad\Delta'=\cos\lambda,\quad 0\le\lambda\le\tfrac\pi2,
\end{equation}
where \(S^x,S^y,S^z\) are the spin matrices with eigenvalues \(\pm\frac12\), and \(S^\pm=S^x\pm\ii S^y\). The value \(\lambda=0\) is the isotropic Heisenberg antiferromagnet. The theorems on correlations are for
\begin{equation}\label{eq:range}
 \tfrac12\le\Delta'\le1,\quad\text{that is}\quad0\le\lambda\le\tfrac\pi3 .
\end{equation}
Throughout the paper
\begin{equation}\label{eq:par}
 \alpha=\frac1{2K}=1-\frac\lambda\pi,\qquad K=\frac\pi{2(\pi-\lambda)},\qquad v=\frac{\pi\sin\lambda}{2\lambda},\quad\text{and }v=\frac\pi2\text{ for }\lambda=0 .
\end{equation}
In the range \eqref{eq:range} we have \(\alpha\in[\frac23,1]\) and \(K\in[\frac12,\frac34]\).

The ring has a unique ground state (see Section~\ref{ssec:ham}). Let \(E_N\) be its energy and \(\langle\cdot\rangle_N\) the expectation in it, and put \(\cH_N=H_N-E_N\ge0\). For local operators \(A_1,\dots,A_p\) and \(T_1,\dots,T_{p-1}\ge0\) let
\begin{equation}\label{eq:corr}
 \bigl\langle A_1\ee^{-T_1\cH}A_2\ee^{-T_2\cH}\cdots\ee^{-T_{p-1}\cH}A_p\bigr\rangle=\lim_{N\to\infty}\bigl\langle A_1\ee^{-T_1\cH_N}A_2\ee^{-T_2\cH_N}\cdots\ee^{-T_{p-1}\cH_N}A_p\bigr\rangle_N .
\end{equation}
In the range \eqref{eq:range} this limit exists, and it is the correlation of the infinite chain with its own generator \(\cH\ge0\) of the time evolution (Proposition~\ref{prop:infinite}). At equal times we write
\begin{equation}\label{eq:t}
 t(r)=(-1)^r\langle S^+_0S^-_r\rangle,\qquad t_z(r)=(-1)^r\langle S^z_0S^z_r\rangle\qquad(r\ge1).
\end{equation}
We use the following results of our earlier papers \cite{PeiS,PeiH,PeiJ}. In the range \eqref{eq:range} the function \(t\) is positive and \(t(\lfloor\rho r\rfloor)/t(r)\to\rho^{-\alpha}\) as \(r\to\infty\), uniformly for \(\rho\) in compact subsets of \((0,\infty)\). For \(\frac12\le\Delta'<1\) the function \(t_z(r)\) is positive for large \(r\) and \(t_z(\lfloor\rho r\rfloor)/t_z(r)\to\rho^{-2K}\). So \(t(r)=r^{-\alpha+o(1)}\) and \(t_z(r)=r^{-2K+o(1)}\).

\subsection{Results}\label{ssec:results}

\begin{main}[Spin flips]\label{thm:flips}
Let \(\frac12\le\Delta'\le1\) and \(p\ge2\), let \(\sigma_1,\dots,\sigma_p\in\{+1,-1\}\), \(z_1,\dots,z_p\in\R\) and \(t_1,\dots,t_{p-1}>0\). Let \(x_i\in\Z\) and \(T_k\ge0\) depend on the integer \(R\), with \(x_i/R\to z_i\) and \(T_k/R\to t_k\) as \(R\to\infty\). Put \(\zeta_i=z_i+\ii v(t_1+\dots+t_{i-1})\). If \(\sum_i\sigma_i=0\), then
\begin{equation}\label{eq:flips}
 t(R)^{-p/2}\,\prod_{i=1}^p(-1)^{x_i}\,\bigl\langle S^{\sigma_1}_{x_1}\ee^{-T_1\cH}S^{\sigma_2}_{x_2}\cdots\ee^{-T_{p-1}\cH}S^{\sigma_p}_{x_p}\bigr\rangle\longrightarrow\prod_{i<j}\abs{\zeta_i-\zeta_j}^{\alpha\sigma_i\sigma_j}.
\end{equation}
If \(\sum_i\sigma_i\ne0\), the correlation is zero.
\end{main}

The sites \(x_i\) need not be different. All times are different, and their differences are of order \(R\). For \(p=2\) the theorem says that
\begin{equation}\label{eq:twopoint}
 (-1)^x\langle S^-_0\,\ee^{-T\cH}S^+_x\rangle=(1+o(1))\,\frac{t(R)\,R^{\alpha}}{(x^2+v^2T^2)^{\alpha/2}}\qquad\text{if }\frac xR\to z,\ \frac TR\to t_1>0 .
\end{equation}

\begin{mcor}[Spectral measure of one spin]\label{cor:spectral}
\begin{enumerate}
\item[\textup{(a)}] Let \(\frac12\le\Delta'\le1\), and let \(\mu\) be the measure on \([0,\infty)\) with \(\int\ee^{-TE}\,\dd\mu(E)=\langle S^-_0\,\ee^{-T\cH}S^+_0\rangle\) for all \(T\ge0\), that is, the spectral measure of \(\cH\) in the state that arises from the ground state by one spin flip. Then
\begin{equation}\label{eq:spectral}
 \frac{\mu([0,E])}{t(\lfloor1/E\rfloor)}\longrightarrow\frac{v^{-\alpha}}{\Gamma(1+\alpha)}\qquad(E\downarrow0).
\end{equation}
In particular \(\mu([0,E])=E^{\alpha+o(1)}\). At \(\Delta'=\frac12\), where \(v=\frac{3\sqrt3}4\),
\begin{equation}\label{eq:spectralhalf}
 E^{-2/3}\mu([0,E])\longrightarrow\frac{A\,v^{-2/3}}{\Gamma(5/3)}=0.24935\ldots,\qquad A=\frac{9\,\Gamma(2/3)^2}{4\pi^{2/3}\,\Gamma(1/3)^2} .
\end{equation}
\item[\textup{(b)}] Let \(\frac12\le\Delta'<1\) and let \(\mu_z\) be the measure with \(\int\ee^{-TE}\,\dd\mu_z(E)=\langle S^z_0\,\ee^{-T\cH}S^z_0\rangle\). Then \(\mu_z([0,E])/t_z(\lfloor1/E\rfloor)\to v^{-2K}/\Gamma(1+2K)\) as \(E\downarrow0\).
\end{enumerate}
\end{mcor}

At \(\Delta'=1\) the rotation invariance gives more.

\begin{mcor}[Directions in a plane at \(\Delta'=1\)]\label{cor:plane}
Let \(\Delta'=1\), let \(\eb,\eb'\) be orthonormal vectors in \(\R^3\), let \(\ab_1,\dots,\ab_p\) be real linear combinations of \(\eb\) and \(\eb'\), and put \(a_i^{\pm}=\ab_i\cdot\eb\pm\ii\,\ab_i\cdot\eb'\). Under the assumptions of Theorem~\textup{\ref{thm:flips}} on \(x_i\) and \(T_k\)
\begin{multline*}
 t(R)^{-p/2}\prod_{i=1}^p(-1)^{x_i}\bigl\langle(\ab_1\cdot\Sb_{x_1})\,\ee^{-T_1\cH}\cdots\ee^{-T_{p-1}\cH}(\ab_p\cdot\Sb_{x_p})\bigr\rangle\\
 \longrightarrow\ 2^{-p}\sum_{\substack{\sigma\in\{\pm1\}^p\\ \sum\sigma_i=0}}\ \prod_{i=1}^pa_i^{\sigma_i}\prod_{i<j}\abs{\zeta_i-\zeta_j}^{\sigma_i\sigma_j}.
\end{multline*}
\end{mcor}

For \(p=2\) the right side is \(\ab_1\cdot\ab_2/(2\abs{\zeta_1-\zeta_2})\), and for odd \(p\) it is zero.

For \(\Delta'<1\) we also treat products that contain \(S^z\).

\begin{main}[Spin flips and \(S^z\)]\label{thm:mixed}
Let \(\frac12\le\Delta'<1\) and \(p\ge2\). Let \(I\cup J=\{1,\dots,p\}\) be a partition. For \(i\in I\) let \(A_i=S^{\sigma_i}_{x_i}\) with \(\sigma_i\in\{\pm1\}\), and for \(i\in J\) let \(A_i=S^z_{x_i}\). Let \(x_i\), \(T_k\) and \(\zeta_i\) be as in Theorem~\textup{\ref{thm:flips}}. Let \(m=\abs J\), and let \(m'\) be the number of \(i\in J\) with \(1<i<p\). Suppose that
\begin{equation}\label{eq:mcond}
 m'\Bigl(K-\frac1{4K}\Bigr)<4 .
\end{equation}
If \(\sum_{i\in I}\sigma_i=0\), then
\begin{equation}\label{eq:mixed}
\begin{aligned}
 &t(R)^{-\abs I/2}\,t_z(R)^{-m/2}\,\prod_{i=1}^p(-1)^{x_i}\,\bigl\langle A_1\ee^{-T_1\cH}A_2\cdots\ee^{-T_{p-1}\cH}A_p\bigr\rangle\longrightarrow\ 2^{-m/2}\prod_{\substack{i<j\\ i,j\in I}}\abs{\zeta_i-\zeta_j}^{\alpha\sigma_i\sigma_j}\\
 &\qquad\qquad\times\sum_{\substack{s\in\{\pm1\}^J\\ \sum s_a=0}}\ \prod_{a\in J,\,i\in I}\Bigl(\frac{\zeta_a-\zeta_i}{\abs{\zeta_a-\zeta_i}}\Bigr)^{s_a\sigma_i}\prod_{\substack{a<b\\ a,b\in J}}\abs{\zeta_a-\zeta_b}^{2Ks_as_b}.
\end{aligned}
\end{equation}
For odd \(m\) the sum is empty and the limit is zero. If \(\sum_{i\in I}\sigma_i\ne0\), the correlation is zero.
\end{main}

The number \(K-\frac1{4K}\) decreases from \(\frac5{12}\) at \(\Delta'=\frac12\) to \(0\) for \(\Delta'\to1\). So \eqref{eq:mcond} allows \(m'\le9\) at \(\Delta'=\frac12\), and the allowed number tends to infinity as \(\Delta'\to1\). We expect that the condition is not necessary, see Section~\ref{ssec:notproved}. The right side of \eqref{eq:mixed} is real, because complex conjugation replaces \(s\) by \(-s\).

The proofs rest on two results on the row matrices of the six-vertex model, which hold for \(0\le\Delta'\le1\). Let
\begin{equation}\label{eq:weights}
 a(u)=\frac{\sin(\lambda(1-u))}{\sin\lambda},\qquad b(u)=\frac{\sin(\lambda u)}{\sin\lambda},\qquad c=1,
\end{equation}
and \(a(u)=1-u\), \(b(u)=u\) for \(\lambda=0\). Let \(T(u)\) be the row-to-row matrix of the six-vertex model with these weights on a ring of \(N\) vertices, for \(u\in\C\) (Section~\ref{ssec:rows}). The spectral parameter is scaled such that the physical range is \(0\le u\le1\) and \(a=b\) at \(u=\frac12\). The matrices \(T(u)\) are normal, they commute with each other and with
\begin{equation}\label{eq:Htilde}
 \widetilde H_N=\GG H_N\GG^{-1}=\sum_j\bigl(-S^x_jS^x_{j+1}-S^y_jS^y_{j+1}+\Delta'S^z_jS^z_{j+1}\bigr),\qquad\GG=\prod_{j\text{ odd}}2S^z_j .
\end{equation}
Let \(\Omega\) be the common eigenvector that is the Perron vector of \(T(\frac12)\) in the space \(\sum_jS^z_j=0\), and let \(\Lambda_0(u)\) be the eigenvalue of \(T(u)\) on \(\Omega\).

\begin{main}[The norm of the row matrices]\label{thm:strip}
Let \(0\le\lambda\le\frac\pi2\) and let \(N\ge2\) be even. For all \(u\in\C\) with \(0\le\re u\le1\)
\begin{equation}\label{eq:strip}
 \nrm{T(u)}=\abs{\Lambda_0(u)}>0 .
\end{equation}
If \(0<\re u<1\), then \(\abs{\Lambda(u)}<\abs{\Lambda_0(u)}\) for the eigenvalue \(\Lambda(u)\) on every common eigenvector of all \(T(u')\) that is orthogonal to \(\Omega\).
\end{main}

\begin{main}[Energies and row matrices]\label{thm:energy}
Let \(0\le\lambda\le\frac\pi2\). For each even \(N\) choose a common eigenvector of all \(T(u)\) on the ring of length \(N\). Let \(\Lambda_N(u)\) be the eigenvalue of \(T(u)\), let \(\varepsilon_N\ge0\) be the difference between the energy of this vector for \(\widetilde H_N\) and the lowest energy, and let \(D_N=-\log\abs{\Lambda_N(\frac12)/\Lambda_0(\frac12)}\in[0,\infty]\). If \(D_N\to D\in[0,\infty]\) along a sequence \(N\to\infty\), then along this sequence
\begin{equation}\label{eq:energy}
 v\tanh D\ \le\ \liminf\varepsilon_N\ \le\ \limsup\varepsilon_N\ \le\ vD .
\end{equation}
\end{main}

Both inequalities say little for energies of order one. For small \(D\) they say that \(\varepsilon=vD+O(D^3)\), uniformly in the eigenvector. So at large scales \(\ee^{-T\cH_N}\) acts like the power \(vT\) of the row matrix with \(a=b\), and this is the origin of the velocity. Theorem~\ref{thm:energy} does not resolve energies of order \(1/N\) on the ring of length \(N\).

\subsection{How the proof works}\label{ssec:how}

The chain and the row matrices have the same eigenvectors. On the ring we compare \(\ee^{-T_k\cH_N}\) with even powers of \(U=T(\frac12)/\Lambda_0(\frac12)\). By Theorem~\ref{thm:energy} the difference is of relative size \(R^{-2}\) on states with \(D\) of order \(1/R\), and it is exponentially small on the others. If only even powers of \(U\) occur, the correlation is one of the six-vertex model with \(a=b\), whose limit is known. We have to show that a difference of size \(R^{-2}\) in the operator norm gives a small error relative to \(t(R)^{p/2}\), which is itself a power of \(R\). For this we need a bound for one spin between powers of \(U\) (Proposition~\ref{prop:norm}):
\begin{equation}\label{eq:introbound}
 \nrm{U^sS^\pm_xU^s}\le C\,t(s)^{1/2}\qquad\text{for all even }N\ge4s .
\end{equation}
The point is that the bound holds in the operator norm, on all vectors, and uniformly in the length of the ring. We get it from two applications of the inequality of Cauchy and Schwarz, which lead to the partition function of a torus with \(4s\) columns and \(4s\) rows and four split edges.

Theorem~\ref{thm:strip} is proved by reflection positivity. For \(0<\re u<1\) the operator \(T(u)T(u)^*\) maps the cone of positive semidefinite matrices to itself, when a vector of the ring is written as a matrix with one index for each half of the ring. The Perron vector \(\Omega\) is a positive definite matrix, and this gives the claim. For Theorem~\ref{thm:energy} let \(g=-\log\abs{\Lambda/\Lambda_0}\). By Theorem~\ref{thm:strip} we have \(g\ge0\) in the strip. An identity of two rows shows that \(g\) vanishes on both edges of the strip in the limit \(N\to\infty\) (Figure~\ref{fig:strip}). A positive superharmonic function with zero boundary values is explicit enough to compare its value at \(u=\frac12\) with its derivative at \(u=0\), which is the energy.

\begin{figure}[t]
\centering
\begin{tikzpicture}[xscale=1.35,>=Stealth]
\fill[ink!7] (0,-1.7) rectangle (7,1.7);
\draw[very thick,ink] (0,-1.7)--(0,1.7) (7,-1.7)--(7,1.7);
\draw[dashed,ink!70] (3.5,-1.7)--(3.5,1.7);
\draw[->,gray] (-1.1,0)--(8.3,0) node[right,black]{\small\(\re u\)};
\foreach \y in {1.2,0.62,-0.85,-1.35} \draw[minuscol,thick] (3.42,\y-.08)--(3.58,\y+.08) (3.42,\y+.08)--(3.58,\y-.08);
\fill[ink] (0,0) circle (2.2pt) (3.5,0) circle (2.2pt) (7,0) circle (2.2pt);
\node[below left] at (0,0) {\small\(0\)};
\node[below right] at (3.5,0) {\small\(\frac12\)};
\node[below right] at (7,0) {\small\(1\)};
\node[left] at (-0.2,1.05) {\small\(g=0\)};
\node[right] at (7.2,1.05) {\small\(g=0\)};
\node[right] at (3.75,1.2) {\small zeros of \(\Lambda/\Lambda_0\)};
\node at (1.75,-0.9) {\small\(g>0\)};
\node[align=center,below] at (0,-1.8) {\small energy: \(\varepsilon=\frac v\pi\,\partial_xg(0)\)};
\node[align=center,below] at (3.5,-1.8) {\small row with \(a=b\): \(D=g(\frac12)\)};
\end{tikzpicture}
\caption{The function \(g=-\log\abs{\Lambda/\Lambda_0}\) in the strip \(0\le\re u\le1\) in the limit of a long ring. It is positive inside, vanishes on both edges, and is harmonic except at the zeros of \(\Lambda/\Lambda_0\), which lie on the line \(\re u=\frac12\).}
\label{fig:strip}
\end{figure}

\subsection{Earlier work}\label{ssec:earlier}

\paragraph{Predictions.} The free-boson description of the chain goes back to Luther and Peschel \cite{LP} and Haldane \cite{Hal80}, and the velocity \(v\) to des Cloizeaux and Gaudin \cite{dCG}. The amplitudes at equal times were predicted in \cite{LZ,Luk,LT}, and for \(\Delta'=1\), where \(t(r)\) is expected to contain the factor \((\log r)^{1/2}\), in \cite{Aff98}. The power law for the local spectral measure is standard in the theory of nuclear magnetic relaxation, usually as a statement on low temperatures, see \cite{Schulz,Sachdev,CBGK} and the book \cite{Gia}. We found no proof of it.

\paragraph{Correlations in time.} For the chain in a magnetic field, form factor expansions give the behaviour of time-dependent correlations at large distances and times, under assumptions on the convergence of the expansions \cite{KKMSTdyn,Koz18,Koz19}. See \cite{KKMT} for products of many operators at equal times, \cite{KM} for a derivation of the free boson from assumptions on the form factors, and \cite{CHM} for numerical sums. By renormalization group methods Benfatto and Mastropietro \cite{BM01} proved the asymptotics of \(\langle S^zS^z\rangle\) in space and imaginary time for small \(\abs{\Delta'}\), and relations between exponents and the velocity \cite{BM}. They do not treat \(S^\pm\), which is not local in terms of the fermions. At \(\Delta'=0\) the chain is a free fermion. Ryan \cite[Theorem~1.2]{Ryan} determined there the decay of the correlation of two spins \(S^x\) in space and imaginary time, from the results of Li and Mahfouf \cite{LiM} on the quantum Ising chain. The same paper proves the existence of the correlations of the infinite chain in imaginary time for \(0\le\Delta'\le1\) \cite[Theorem~1.1]{Ryan}. To our knowledge Theorem~\ref{thm:flips} is the first proof of a scaling limit for \(S^\pm\) in space and time at a fixed \(\Delta'\ne0\).

\paragraph{The height function.} For \(S^z\) in smooth averages less is new. The height function of the six-vertex model with fixed weights \(a\ne b\) in our range converges to the Gaussian free field \cite[Theorem~3.3]{DKLM}. The random-cluster model in continuous time, which corresponds to the chain, is treated in \cite{DLM} and in \cite[Corollary~1.10]{DKKMO}. The corollary compares it with the isotropic model on the square lattice. It is stated there as a consequence of estimates that are uniform in the anisotropy, without a detailed proof. Together with \cite{DKLM} it suggests the limit of smooth averages of \(S^z\) in space and imaginary time, with the same velocity. We do not use it.

\paragraph{Row matrices.} That commuting row matrices at different spectral parameters describe the same theory in different frames was explained by Thacker \cite{Thacker}, by a formal argument for models with a mass gap. Analyticity and the inversion of two rows were used by Stroganov \cite{Strog}, Baxter \cite{Bax82} and Kl\"umper and Pearce \cite{KP} to compute eigenvalues, under assumptions on their zeros. A bound of the type of Theorem~\ref{thm:strip} for \(0<\Delta'<1\), with an explicit scalar \(F(u)^N\) in place of \(\abs{\Lambda_0(u)}\) and with a factor \(1+o(1)\) for \(N\to\infty\), uniformly on compact parts of the closed strip, is contained in an \mbox{OpenAI} manuscript \cite[Section~7]{OAIc}. We take the proof of Lemma~\ref{lem:edge} below from Lemmas~7.12 and~7.13 there, and the first step in the proof of Proposition~\ref{prop:velocity} is modelled on Lemma~7.14 there. That manuscript does not consider the chain. We did not find Theorem~\ref{thm:strip} for finite \(N\), or Theorem~\ref{thm:energy}, in the literature. We could not consult the full text of all older papers on the inversion method, among them \cite{Bax82,KP}. The idea to write a state as a matrix and to use a cone of positive matrices is that of Lieb \cite{Lieb89}, and reflection positivity for lattice models is developed in \cite{FILS}. Crawford, Ng and Starr \cite{CNS} combined reflection positivity with commuting row matrices to bound the emptiness formation probability of the XXZ chain.

\subsection{Inputs and their status}\label{ssec:inputs}

Theorems~\ref{thm:strip} and~\ref{thm:energy} are proved here in full, from classical facts. The other results also use the statements in Table~\ref{tab:inputs}. They are taken from four preprints of the author, which have not been refereed. These papers rest on further recent preprints: on \cite{DKLM} and \cite{ADHLM}, for \(\Delta'<1\) also on an \mbox{OpenAI} manuscript on the Gaussian limit of the height \cite{OAI225} and on \cite{PeiU}, and for \(\Delta'=1\) on Theorem~16.1 of the \mbox{OpenAI} manuscript \cite{OAI223}, which uses \cite{DKKMO}. The results of \cite{PeiJ} on \(S^z\), which we use in Theorem~\ref{thm:mixed} and in Corollary~\ref{cor:spectral}\textup{(b)}, also rest on \cite{PeiET} and on the preprints that are listed in \cite[Section~1.6]{PeiJ}. The precise lists are in \cite[Section~1.5]{PeiH}, \cite[Section~1.6]{PeiJ} and in the introductions of \cite{PeiT,PeiS}. The value \eqref{eq:spectralhalf} also uses \cite{PeiO}.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.29\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}@{}}
\toprule
source & what is used & where\\
\midrule
\cite[Theorems~1 to~3 and the proof of Lemma~3.1]{PeiS} & split edges for \(\frac12\le\Delta'<1\), on tori and in the plane; the function \(t\) & all results for \(\Delta'<1\)\\
\cite[Lemma~2.3, Theorems~1, 6 and~7(a)]{PeiH} & the same for \(\Delta'=1\), and the partition function & \(\Delta'=1\)\\
\cite[Theorem~1]{PeiT} & the partition function of the torus for \(\Delta'<1\) & Proposition~\ref{prop:norm}\\
\cite[Theorems~1 and~4(a), Propositions~2.1 and~8.4, Lemmas~8.1 and~8.2]{PeiJ} & split edges together with \(S^z\), local functions & Theorem~\ref{thm:mixed}, Corollary~\ref{cor:spectral}(b), Propositions~\ref{prop:norm}, \ref{prop:iso} and~\ref{prop:infinite}\\
\cite[Theorem~4]{PeiS} & the constant \(A\) at \(\Delta'=\frac12\) & only \eqref{eq:spectralhalf}\\
\bottomrule
\end{tabular}
\caption{Statements on the six-vertex model with \(a=b\) that are used in this paper. All of these papers are preprints that have not been refereed.}
\label{tab:inputs}
\end{table}

The proofs in these papers, and the statements that they take from other preprints, were checked only with AI assistance. No human referee has checked them, or this paper. We state the theorems without conditions on this basis.

\subsection{What is not proved}\label{ssec:notproved}

\emph{Any number of \(S^z\).} The condition \eqref{eq:mcond} would disappear if \(\nrm{U^sS^z_xU^s}\le C\,t_z(s)^{1/2}\) held for all even \(N\ge4s\). By the proof of Proposition~\ref{prop:norm} this follows if the expectation of the product of four operators \(S^z\) on the torus with \(4s\) columns and rows, at the positions in Figure~\ref{fig:marks}, is at most \(C\,t_z(s)^2\). The staggered part of \(S^z\) is a combination of the electric fields of \cite{PeiJ}, and their correlations on tori are treated in \cite{PeiET}. The remaining part is the function \(F_v\) in \eqref{eq:Szdec}. For its products on the torus we have no bound that is good enough. This is the open point.

\emph{Equal times.} We do not treat correlations in which some of the times are equal and others are not. If all times are equal, the limits are in \cite{PeiS,PeiH,PeiJ}.

\emph{Other questions.} We give no rates of convergence, and nothing on real times. We do not prove that \(r^\alpha t(r)\) converges, except for \(\Delta'=\frac12\), where it is known. For \(\Delta'<\frac12\) the limits of the correlations at \(a=b\) are not known, while Theorems~\ref{thm:strip} and~\ref{thm:energy} hold for \(0\le\Delta'\le1\).

\section{Row matrices}\label{sec:rows}

\subsection{Definitions and classical facts}\label{ssec:rows}

Let \(0\le\lambda\le\frac\pi2\), and let \(a(u),b(u)\) be as in \eqref{eq:weights}. The operator \(L(u)\) acts on the product of an auxiliary space \(\C^2\) and the space \(\C^2\) of a site. Both have the basis \(\{\lvert0\rangle,\lvert1\rangle\}\). For the states \(x\) of the auxiliary space and \(\sigma\) of the site
\begin{equation}\label{eq:L}
 L(u)\lvert x,x\rangle=a(u)\lvert x,x\rangle,\qquad L(u)\lvert x,1-x\rangle=b(u)\lvert x,1-x\rangle+\lvert1-x,x\rangle .
\end{equation}
We write \(L_j(u)\) if the site is the site \(j\) of the ring. Let \(M(u)=L_1(u)L_2(u)\cdots L_N(u)\) and let \(M_{xy}(u)\) be its matrix elements with respect to the auxiliary space, which are operators on \((\C^2)^{\otimes N}\). Then \(T(u)=M_{00}(u)+M_{11}(u)\). The state \(\sigma=1\) stands for \(S^z=\frac12\). Bars denote the complex conjugation of matrix elements in the standard basis, and stars the adjoint.

Let \(\mathsf P\) be the exchange of the two factors of \(\C^2\otimes\C^2\) and \(\Rc(w)=\mathsf PL(w)\). This operator is symmetric. Its eigenvalues are \(a(w)\) (twice) and \(1\pm b(w)\). For real \(w\) with \(\abs w<1\) they are positive, since \(\abs{\sin(\lambda w)}<\sin\lambda\) for \(0<\lambda\le\frac\pi2\). So
\begin{equation}\label{eq:Rpos}
 \Rc(w)\text{ is real, symmetric and positive definite for }-1<w<1 .
\end{equation}
The following facts are classical, see \cite{Bax}.

\begin{enumerate}
\item[(F1)] \emph{Yang--Baxter equation.} \(\Rc(u-v)\,\bigl(M(u)\otimes M(v)\bigr)=\bigl(M(v)\otimes M(u)\bigr)\,\Rc(u-v)\), where \((M(u)\otimes M(v))_{(x,x'),(y,y')}=M_{xy}(u)M_{x'y'}(v)\). This holds for any product of consecutive \(L_j\) in place of \(M\). So the matrices \(T(u)\), \(u\in\C\), commute.
\item[(F2)] \emph{Crossing.} Let \(\mathsf F\) be the exchange of \(\lvert0\rangle\) and \(\lvert1\rangle\) on one factor, and let \(\mathrm t_a\) and \(\mathrm t_s\) be the transpositions in the auxiliary space and in the site. Then \(L^{\mathrm t_a}=L^{\mathrm t_s}\), \(L\) commutes with \(\mathsf F\otimes\mathsf F\), and \(\mathsf F L(u)^{\mathrm t_a}\mathsf F=L(1-u)\) for \(\mathsf F\) on either factor. Operators on different sites commute. Hence \(T(u)^{\mathrm t}=T(1-u)\) and
\begin{equation}\label{eq:adjoint}
 T(u)^*=T(1-\bar u).
\end{equation}
So the \(T(u)\) are normal, and they have a common orthonormal basis of eigenvectors. For an eigenvalue \(\Lambda(u)\) on a common eigenvector \(\overline{\Lambda(u)}=\Lambda(1-\bar u)\).
\item[(F3)] \emph{Positivity.} For \(0<u<1\) all weights are positive. Then \(T(u)\) has nonnegative entries and preserves \(\sum_jS^z_j\). On each eigenspace of \(\sum_jS^z_j\) its diagonal is positive and it is irreducible. So it has there a simple eigenvalue, with a positive eigenvector, that is larger than the modulus of all others.
\end{enumerate}

Let \(\Omega\) be the normalized positive eigenvector of \(T(\frac12)\) in the space \(\sum_jS^z_j=0\). All \(T(u)\) commute with \(T(\frac12)\) and preserve this space, so \(\Omega\) is an eigenvector of all of them. The eigenvalues \(\Lambda_0(u)=\langle\Omega,T(u)\Omega\rangle\), and \(\Lambda(u)\) for every common eigenvector, are entire functions of \(u\), namely trigonometric polynomials, or polynomials if \(\lambda=0\).

\subsection{The norm of the row matrices}\label{ssec:norm}

In this section we prove Theorem~\ref{thm:strip}. Let \(N=2n\), \(0<\re u<1\), and
\begin{equation*}
 v'=1-\bar u,\qquad w=u-v'=2\re u-1\in(-1,1),\qquad \mathsf K(u)=T(u)T(u)^*=T(u)T(v').
\end{equation*}

\paragraph{Reflection.} We cut the ring into the sites \(1,\dots,n\) and \(n+1,\dots,2n\). Let \(\theta\) map a state of the left half to the state of the right half that has at the site \(2n+1-i\) the reversed spin of the site \(i\). A vector \(\psi\) of the ring is written as the \(2^n\times2^n\) matrix with the entries \(\psi(l,\theta k)\), where \(l,k\) run over the basis states of the left half. Let \(M^{\mathrm L}\) and \(M^{\mathrm R}\) be the products of the \(L_j(u)\) over the two halves. By (F2)
\begin{equation}\label{eq:mirror}
 \theta^{-1}M^{\mathrm R}_{yx}(u)\,\theta=M^{\mathrm L}_{xy}(1-u)=\overline{M^{\mathrm L}_{xy}(1-\bar u)} .
\end{equation}
Indeed the reflection reverses the order of the sites, which transposes the auxiliary space, and the spin reversal turns \(L(u)^{\mathrm t_a}\) into \(L(1-u)\). Since \(T(u)=\sum_{x,y}M^{\mathrm L}_{xy}(u)M^{\mathrm R}_{yx}(u)\) and \(1-\bar v'=u\), we obtain on matrices \(\psi\), where \(B\otimes\overline{B'}\) acts as \(\psi\mapsto B\psi B'^*\),
\begin{equation*}
 \mathsf K(u)=\sum_{\gamma,\delta}X_{\gamma\delta}\otimes\overline{\widetilde X_{\gamma\delta}},\qquad X_{\gamma\delta}=M^{\mathrm L}_{xy}(u)M^{\mathrm L}_{x'y'}(v'),\quad\widetilde X_{\gamma\delta}=M^{\mathrm L}_{xy}(v')M^{\mathrm L}_{x'y'}(u),
\end{equation*}
with \(\gamma=(x,x')\) and \(\delta=(y,y')\).

\paragraph{Positivity.} By (F1) \(\widetilde X=\Rc(w)X\Rc(w)^{-1}\), and by \eqref{eq:Rpos} \(\Rc(w)=Q^2\) with a real symmetric positive definite \(Q\). Put \(Y=QXQ^{-1}\), so \(X=Q^{-1}YQ\) and \(\widetilde X=QYQ^{-1}\). In the sum over \(\gamma\) and \(\delta\) the matrices \(Q\) and \(Q^{-1}\) cancel, since they are real and symmetric. So
\begin{equation}\label{eq:cone}
 \mathsf K(u)\psi=\sum_{\gamma,\delta}Y_{\gamma\delta}\,\psi\,Y_{\gamma\delta}^* .
\end{equation}
Hence \(\mathsf K(u)\) maps the cone \(\cP\) of positive semidefinite matrices into itself.

\begin{lemma}\label{lem:definite}
Let \(\Psi\in\cP\), \(\Psi\ne0\), and suppose that for all \(u\) with \(0<\re u<1\) the matrix \(\Psi\) is an eigenvector of \(\mathsf K(u)\). Then \(\Psi\) is positive definite.
\end{lemma}

\begin{proof}
Let \(\mathsf K(u)\Psi=k\Psi\). By \eqref{eq:cone} each term satisfies \(0\le Y_{\gamma\delta}\Psi Y_{\gamma\delta}^*\le k\Psi\). So \(Y_{\gamma\delta}\) maps the range \(W\) of \(\Psi\) into itself. The \(X_{\gamma\delta}\) are linear combinations of the \(Y_{\gamma\delta}\), so they also map \(W\) into itself. Let \(f\perp W\) and \(g\in W\). Then the entire function \(\langle f,M^{\mathrm L}_{xy}(u)M^{\mathrm L}_{x'y'}(u')g\rangle\) of \((u,u')\in\C^2\) vanishes if \(0<\re u<1\) and \(u'=1-\bar u\). On this set \(u-u'\) is real, \(u+u'-1\) is imaginary, and they are independent. So the function is identically zero. In particular \(W\) is invariant under all operators \(M^{\mathrm L}_{xy}(0)M^{\mathrm L}_{x'y'}(0)\).

We have \(L(0)=\mathsf P\). So \(M^{\mathrm L}_{xy}(0)=e^{(n)}_{yx}\,\mathsf U\), where \(\mathsf U\lvert\sigma_1\cdots\sigma_n\rangle=\lvert\sigma_2\cdots\sigma_n\sigma_1\rangle\) and \(e^{(j)}_{yx}=\lvert y\rangle\langle x\rvert\) at the site \(j\). Let \(\cA\) be the algebra generated by the products \(e^{(n)}_{yx}\mathsf U\,e^{(n)}_{y'x'}\mathsf U\). Summing over \(x=y\) and \(x'=y'\) we find \(\mathsf U^2\in\cA\), and \(\mathsf U^{-2}\in\cA\) because \(\mathsf U\) has finite order. Summing only over \(x'=y'\) we find \(e^{(n)}_{yx}\mathsf U^2\in\cA\), so \(e^{(n)}_{yx}\in\cA\). Summing only over \(x=y\) we find \(\mathsf Ue^{(n)}_{y'x'}\mathsf U=(\mathsf Ue^{(n)}_{y'x'}\mathsf U^{-1})\mathsf U^2\in\cA\), so \(\cA\) contains the \(e^{(j)}_{y'x'}\) for the site \(j\) next to \(n\) on the ring of \(n\) sites. Conjugation with powers of \(\mathsf U^2\) gives these operators for all sites. So \(\cA\) is the algebra of all matrices, and \(W\) is the whole space.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:strip}}]
Let \(0<\re u<1\). As \(\mathsf K(u)\ge0\), the limit \(Q_u=\lim_{m\to\infty}(\mathsf K(u)/\nrm{\mathsf K(u)})^m\) is the projection to the eigenspace of the largest eigenvalue \(\nrm{\mathsf K(u)}=\nrm{T(u)}^2\). Here \(T(u)\ne0\), because its matrix element between the two states with alternating spins is \(c^N=1\). The map \(Q_u\) preserves \(\cP\), and \(\cP\) spans the space of all matrices. So there is \(\psi_u\in\cP\), \(\psi_u\ne0\), with \(\mathsf K(u)\psi_u=\nrm{T(u)}^2\psi_u\).

First let \(u=\frac12\). The entry \(\psi(l,\theta k)\) has the total spin \(\sum_jS^z_j\) equal to the spin of \(l\) minus the spin of \(k\). So the part of \(\psi_{1/2}\) with total spin zero is the block diagonal part of a positive semidefinite matrix that is not zero. It is again in \(\cP\) and not zero, and it is an eigenvector of \(T(\frac12)^2\) for the eigenvalue \(\nrm{T(\frac12)}^2\). By (F3) the largest eigenvalue of \(T(\frac12)^2\) in this space is simple, with the eigenvector \(\Omega\). So \(\Omega\in\cP\) up to a sign, which is positive, because the trace of the matrix \(\Omega\) is positive. As \(\Omega\) is an eigenvector of all \(T(u)\), we have \(\mathsf K(u)\Omega=\abs{\Lambda_0(u)}^2\Omega\), and Lemma~\ref{lem:definite} shows that \(\Omega\) is positive definite.

For general \(u\) both \(\psi_u\) and \(\Omega\) are eigenvectors of the selfadjoint operator \(\mathsf K(u)\), and \(\langle\psi_u,\Omega\rangle=\Tr(\psi_u\Omega)>0\). So the eigenvalues are equal, \(\nrm{T(u)}^2=\abs{\Lambda_0(u)}^2\). For \(\re u\in\{0,1\}\) we have \(\nrm{T(u)}=\abs{\Lambda_0(u)}\) by continuity, and again \(T(u)\ne0\). This proves \eqref{eq:strip}.

Now let \(\psi\perp\Omega\) be a common eigenvector with the eigenvalues \(\Lambda(u)\), and suppose that \(\abs{\Lambda(u)}=\abs{\Lambda_0(u)}\) for one \(u\) in the open strip. The function \(\Lambda/\Lambda_0\) is analytic there with modulus at most one, so it is constant. Hence \(\mathsf K(u)\psi=\abs{\Lambda_0(u)}^2\psi\) in the whole strip. By \eqref{eq:cone} \(\mathsf K(u)\) commutes with the map \(\psi\mapsto\psi^*\), so \(\psi+\psi^*\) and \(\ii(\psi-\psi^*)\) have the same property, and they are orthogonal to \(\Omega\). One of them is not zero. So we may assume \(\psi=\psi^*\ne0\) and \(\Tr(\psi\Omega)=0\). Since \(\Omega\) is positive definite, \(\psi\) has a positive eigenvalue, and there is a largest \(\tau>0\) with \(\Psi=\Omega-\tau\psi\in\cP\). This \(\Psi\) is not zero, it is not positive definite, and \(\mathsf K(u)\Psi=\abs{\Lambda_0(u)}^2\Psi\) in the whole strip. This contradicts Lemma~\ref{lem:definite}.
\end{proof}

\subsection{The Hamiltonian}\label{ssec:ham}

Since \(L(0)=\mathsf P\), the matrix \(T(0)\) is a translation by one site, and \(T(0)^{-1}T'(0)=\sum_j\Rc'_{j,j+1}(0)\). Let \(\kappa=\sin\lambda/\lambda\), and \(\kappa=1\) for \(\lambda=0\). Then \(a'(0)=-\Delta'/\kappa\) and \(b'(0)=1/\kappa\), so
\begin{equation*}
 \Rc'_{j,j+1}(0)=\frac1\kappa\Bigl(2S^x_jS^x_{j+1}+2S^y_jS^y_{j+1}-\Delta'\bigl(\tfrac12+2S^z_jS^z_{j+1}\bigr)\Bigr),\qquad\widetilde H_N=-\frac\kappa2\,T(0)^{-1}T'(0)-\frac{N\Delta'}4 .
\end{equation*}
So the common eigenvectors are eigenvectors of \(\widetilde H_N\). For a common eigenvector with eigenvalues \(\Lambda(u)\) let
\begin{equation}\label{eq:g}
 g(u)=-\log\Bigl|\frac{\Lambda(u)}{\Lambda_0(u)}\Bigr| .
\end{equation}
By Theorem~\ref{thm:strip} \(g\ge0\) for \(0\le\re u\le1\). Since \(\abs{\Lambda(0)}=1\) for all eigenvectors, \(g(0)=0\), and since the energies are real,
\begin{equation}\label{eq:gprime}
 \varepsilon=\frac\kappa2\,\partial_xg(0)\ge0,\qquad u=x+\ii y,
\end{equation}
is the difference between the energy of the vector and the energy of \(\Omega\). If the vector is orthogonal to \(\Omega\), then \(g>0\) in the open strip, and \(g\) is harmonic near \(0\), so \(\partial_xg(0)>0\) by Hopf's lemma. So \(\Omega\) is the unique ground state of \(\widetilde H_N\), and \(\GG^{-1}\Omega\) is that of \(H_N\). Since \(\GG S^\pm_x\GG^{-1}=(-1)^xS^\pm_x\),
\begin{equation}\label{eq:gauge}
 \bigl\langle A_1\ee^{-T_1\cH_N}A_2\cdots\ee^{-T_{p-1}\cH_N}A_p\bigr\rangle_N=\prod_{i:\,A_i=S^\pm_{x_i}}(-1)^{x_i}\ \bigl\langle\Omega,A_1\ee^{-T_1\widetilde\cH}A_2\cdots\ee^{-T_{p-1}\widetilde\cH}A_p\,\Omega\bigr\rangle
\end{equation}
for operators \(A_i\in\{S^+_{x_i},S^-_{x_i},S^z_{x_i}\}\), where \(\widetilde\cH=\GG\cH_N\GG^{-1}\ge0\).

\section{Energies of long rings}\label{sec:energy}

\subsection{Two rows}\label{ssec:tworows}

Let \(\varphi(z)=\bigl(1-b(z)^2\bigr)^N\). By the addition theorem \(1-b(z)^2=a(z)a(-z)\).

\begin{lemma}\label{lem:edge}
Let \(0\le\lambda\le\frac\pi2\), \(N\ge1\) and \(\abs{\re z}<\frac12\). Then
\begin{equation}\label{eq:edge}
 \bigl\|T(z)T(z+1)-\varphi(z)\bigr\|\le3\,\abs{\varphi(z)}\,\bigl|\tan\tfrac{\pi z}2\bigr|^N .
\end{equation}
\end{lemma}

This is contained in \cite[Lemmas~7.12 and~7.13]{OAIc}, for \(0<\lambda<\frac\pi2\) and with another normalization. We write out the proof in our notation.

\begin{proof}
Both sides are continuous in \(\lambda\), so we may assume \(0\le\lambda<\frac\pi2\). Let \(a=a(z)\), \(b=b(z)\), \(c_+=a(-z)\), \(r=ac_+=1-b^2\) and \(d=2\cos\lambda>0\). Then \(a-c_+=-db\). The weights of the row \(T(z+1)\) are \(a(z+1)=-b\), \(b(z+1)=c_+\) and \(1\). The product \(T(z)T(z+1)\) is the trace over two auxiliary spaces of the product over the sites of \(G=L_1(z)L_2(z+1)\), where the indices now stand for the two auxiliary spaces. The number of ones among \(x_1,x_2,\sigma\) is conserved. On the basis \(\lvert x_1x_2\sigma\rangle=\lvert001\rangle,\lvert010\rangle,\lvert100\rangle\) the operator \(G\) has the matrix
\begin{equation*}
 \begin{pmatrix}bc_+&b&-b\\a&ac_+&0\\c_+&1&-b^2\end{pmatrix},
\end{equation*}
whose columns are the images. So \(\lvert010\rangle+\lvert100\rangle\) is an eigenvector with the eigenvalue \(r\). The same holds after the reversal of all states. Hence the vector \(\lvert01\rangle+\lvert10\rangle\) of the auxiliary space spans an invariant subspace on which \(G=r\) for both states of the site. The trace over the auxiliary spaces is the sum of the contribution of this subspace, which is \(r^N=\varphi(z)\), and of the trace over the three-dimensional quotient. In the quotient let \(e_+=[00]\), \(e_0=\sqrt d\,[01]=-\sqrt d\,[10]\), \(e_-=[11]\), and use the inner product for which they are orthonormal. There \(G=r\,Y\) with \(Y=\frac br\,\mathcal L\), where \(\mathcal L\) multiplies \(e_+\otimes\lvert0\rangle\) and \(e_-\otimes\lvert1\rangle\) by \(-a\), and has the blocks
\begin{equation}\label{eq:blocks}
 \begin{pmatrix}c_+&\sqrt d\\-\sqrt d&-b\end{pmatrix}\text{ on }(e_+\otimes\lvert1\rangle,\,e_0\otimes\lvert0\rangle),\qquad\begin{pmatrix}c_+&-\sqrt d\\\sqrt d&-b\end{pmatrix}\text{ on }(e_-\otimes\lvert0\rangle,\,e_0\otimes\lvert1\rangle).
\end{equation}
Let \(V(z)\) be the trace over the quotient of the product of the operators \(Y\) of the sites. We have to show \(\nrm{V(z)}\le3\abs{\tan\frac{\pi z}2}^N\).

\emph{The line \(\re z=-\frac12\).} Here \(\overline{c_+}=-b\) and \(\abs a^2=\abs b^2+d\), so \(\abs r=\abs a\abs b\). By \eqref{eq:blocks} \(\mathcal L/\abs a\) is unitary, and so is \(Y\). The product over the sites is unitary, and its trace over a three-dimensional space has norm at most \(3\).

\emph{The line \(\re z=\frac12\).} Here \(a=\bar b\) and \(\abs{c_+}^2=\abs b^2+d\), so \(\abs r=\abs b\abs{c_+}\). The transpose of \(\mathcal L\) in the auxiliary space multiplies \(e_+\otimes\lvert1\rangle\) and \(e_-\otimes\lvert0\rangle\) by \(c_+\), and has the blocks
\begin{equation*}
 \begin{pmatrix}-a&-\sqrt d\\\sqrt d&-b\end{pmatrix}\text{ on }(e_+\otimes\lvert0\rangle,\,e_0\otimes\lvert1\rangle),\qquad\begin{pmatrix}-a&\sqrt d\\-\sqrt d&-b\end{pmatrix}\text{ on }(e_-\otimes\lvert1\rangle,\,e_0\otimes\lvert0\rangle).
\end{equation*}
So the transpose of \(Y\) is unitary. Matrix elements that belong to different sites commute. So the transpose of the product is the product of the transposes in the reversed order. It is unitary and has the same trace over the auxiliary space, so again \(\nrm{V(z)}\le3\).

\emph{Between the lines.} For \(\abs{\re z}\le\frac12\) the function \(r\) has no zero. For \(\abs{\operatorname{Im}z}\to\infty\) the entries of \(\mathcal L\) are \(O(\ee^{\lambda\abs{\operatorname{Im}z}})\) and \(b/r\) is \(O(\ee^{-\lambda\abs{\operatorname{Im}z}})\), and for \(\lambda=0\) they are \(O(\abs z)\) and \(O(\abs z^{-1})\). So \(V(z)\) is bounded in the strip, and it has the factor \(b(z)^N\). The function \(\tan\frac{\pi z}2\) has its only zero in this strip at \(z=0\), and this zero is simple. Its modulus is one for \(\re z=\pm\frac12\), and it tends to \(\pm\ii\) for \(\operatorname{Im}z\to\pm\infty\). So for unit vectors \(f,f'\) the function \(\langle f,V(z)f'\rangle(\tan\frac{\pi z}2)^{-N}\) is bounded and analytic in the strip and at most \(3\) in modulus on its boundary. The maximum principle for the strip gives the claim.
\end{proof}

For an eigenvalue \(\Lambda\) on a common eigenvector (F2) gives \(\Lambda(z+1)=\overline{\Lambda(-\bar z)}\). So by Lemma~\ref{lem:edge}
\begin{equation}\label{eq:inversion}
 \Bigl|\frac{\Lambda(z)\,\overline{\Lambda(-\bar z)}}{\varphi(z)}-1\Bigr|\le3\,\bigl|\tan\tfrac{\pi z}2\bigr|^N\qquad(\abs{\re z}<\tfrac12).
\end{equation}
On compact subsets of \(\abs{\re z}<\frac12\) the right side tends to zero as \(N\to\infty\), uniformly for all eigenvectors. So for large \(N\) no \(\Lambda\) has a zero there, and with the notation \eqref{eq:g}
\begin{equation}\label{eq:odd}
 g(z)+g(-\bar z)\to0\quad\text{uniformly on compact subsets of \(\abs{\re z}<\tfrac12\) and for all eigenvectors.}
\end{equation}
By (F2) also \(g(1-\bar u)=g(u)\), so the same holds at the other edge \(\re u=1\).

\subsection{Limits of eigenvalues}\label{ssec:limits}

\begin{proposition}\label{prop:velocity}
For even \(N\to\infty\) let \(r_N=\Lambda_N/\Lambda_0\) be quotients of eigenvalues on common eigenvectors, and suppose that \(r_N\to r\) locally uniformly for \(0<\re u<1\). Let \(g_N=-\log\abs{r_N}\).
\begin{enumerate}
\item[\textup{(a)}] If \(r\equiv0\), then \(\partial_xg_N(0)\to\infty\).
\item[\textup{(b)}] If \(r\not\equiv0\), then \(\partial_xg_N(0)\) converges to a limit \(g'(0)\). There are \(A\ge0\) and an at most countable family of real numbers \(y_k\) such that, with \(p_k=1/\cosh(\pi y_k)\),
\begin{equation}\label{eq:gx}
\begin{gathered}
 g(x)=-\log\abs{r(x)}=\sum_k\artanh\bigl(p_k\sin(\pi x)\bigr)+A\sin(\pi x)\quad(0<x<1),\\
 g'(0)=\pi\Bigl(\sum_kp_k+A\Bigr)<\infty ,
\end{gathered}
\end{equation}
and
\begin{equation}\label{eq:compare}
 \pi\tanh g(\tfrac12)\le g'(0)\le\pi\,g(\tfrac12),
\end{equation}
where \(g(\frac12)=\infty\) is allowed.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Near the edge.} Let \(0<\rho'<\rho<\frac12\), \(y_0\in\R\), and let \(B\) be the disc with centre \(\ii y_0\) and radius \(\rho\). For large \(N\) the function \(g_N\) is harmonic in a neighbourhood of \(\overline B\). For \(t\in\partial B\) let \(t^*=-\bar t\), and let \(\partial_+B\) be the part of \(\partial B\) with \(\re t>0\). Let \(P(z,t)\) be the Poisson kernel of \(B\). By \eqref{eq:odd}
\begin{equation}\label{eq:poisson}
 g_N(z)=\int_{\partial_+B}\bigl[P(z,t)-P(z,t^*)\bigr]\,g_N(t)\,\abs{\dd t}+e_N(z),
\end{equation}
where \(e_N\) is harmonic in \(B\) and tends to zero uniformly for \(\abs{z-\ii y_0}\le\rho'\), and also with its derivatives, uniformly for all eigenvectors. We have \(\abs{z-t^*}^2-\abs{z-t}^2=4\re z\re t\), so
\begin{equation*}
 P(z,t)-P(z,t^*)=\frac{\rho^2-\abs{z-\ii y_0}^2}{2\pi\rho}\cdot\frac{4\re z\re t}{\abs{z-t}^2\abs{z-t^*}^2} .
\end{equation*}
For \(\abs{z-\ii y_0}\le\rho'\) and \(\re z>0\) this lies between two positive multiples of \(\re z\re t\), with constants that depend only on \(\rho\) and \(\rho'\). Since \(g_N\ge0\) on \(\partial_+B\) by Theorem~\ref{thm:strip}, we get with \(I_N=\int_{\partial_+B}\re t\,g_N(t)\,\abs{\dd t}\)
\begin{equation}\label{eq:harnack}
\begin{gathered}
 c\,\re z\,I_N-o(1)\le g_N(z)\le C\,\re z\,I_N+o(1)\quad\text{for }\abs{z-\ii y_0}\le\rho',\ \re z>0,\\
 \partial_xg_N(\ii y_0)\ge c\,I_N-o(1).
\end{gathered}
\end{equation}

\emph{Part} (a). Let \(r\equiv0\) and \(y_0=0\). For a fixed \(z\) in the right half of the disc of radius \(\rho'\) we have \(g_N(z)\to\infty\). So \(I_N\to\infty\) and \(\partial_xg_N(0)\to\infty\).

\emph{The limit of \(g_N\).} Let \(r\not\equiv0\). In each half disc there is a point \(z\) with \(r(z)\ne0\), so \(I_N\) is bounded by the lower bound in \eqref{eq:harnack}. By the upper bound and \eqref{eq:odd} the harmonic functions \(g_N\) are bounded for \(\abs{z-\ii y_0}\le\rho'\). Since \(g_N\) is bounded there, \(\abs r\) is bounded below in the right half of this disc. So \(r\) has no zero there, and \(g_N\to-\log\abs r\). So \(g_N\) converges in the disc, locally uniformly with its derivatives, and by \eqref{eq:odd} the limit vanishes for \(\re z=0\). Here \(y_0\in\R\) and \(\rho'<\frac12\) are arbitrary, and the same holds at the edge \(\re u=1\) by symmetry. Hence \(g=-\log\abs r\) extends continuously by zero to the lines \(\re u=0\) and \(\re u=1\), \(\partial_xg_N(0)\to\partial_xg(0)\), and all zeros of \(r\) in the strip lie on the line \(\re u=\frac12\). We denote them by \(\frac12+\ii y_k\), repeated according to their multiplicity.

\emph{The formula for \(g\).} The function \(g\) is nonnegative and superharmonic in the strip \(0<\re u<1\), and harmonic outside the zeros of \(r\). By the Riesz decomposition \(g=\sum_kG_k+h\) with the Green functions \(G_k\) of the strip with poles at \(\frac12+\ii y_k\), and a harmonic function \(h\) with \(0\le h\le g\). For \(u=x+\ii y\)
\begin{equation*}
 G_k(u)=\frac12\log\frac{\cosh(\pi(y-y_k))+\sin(\pi x)}{\cosh(\pi(y-y_k))-\sin(\pi x)}=\artanh\frac{\sin(\pi x)}{\cosh(\pi(y-y_k))} .
\end{equation*}
The function \(h\) is positive or zero and vanishes at all finite points of the edges. By the map \(u\mapsto\ee^{\ii\pi u}\) to the upper half plane and the representation of positive harmonic functions there, \(h(u)=(A_+\ee^{\pi y}+A_-\ee^{-\pi y})\sin(\pi x)\) with \(A_\pm\ge0\). With \(A=A_++A_-\) and \(y=0\) this is the first formula in \eqref{eq:gx}. For small \(x>0\) the value \(g(x)\) is finite. So \(\sum_kp_k<\infty\), and we may differentiate the sum at \(x=0\).

\emph{The inequalities.} We have \(g(\frac12)=\sum_k\artanh p_k+A\). As \(\artanh p\ge p\), the upper bound in \eqref{eq:compare} follows. The function \(\tanh\) is subadditive on \([0,\infty]\) and \(\tanh A\le A\). So \(\tanh g(\frac12)\le\sum_kp_k+A\), which is the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:energy}}]
The quotients \(\Lambda_N/\Lambda_0\) are analytic and bounded by one for \(0<\re u<1\). So every subsequence contains a further subsequence along which they converge locally uniformly to a function \(r\). If \(r\equiv0\), then \(D=\infty\), and \(\varepsilon_N\to\infty\) by \eqref{eq:gprime} and Proposition~\ref{prop:velocity}(a). Then the lower bound in \eqref{eq:energy} holds along the subsequence, and the upper bound is empty. If \(r\not\equiv0\), then \(D=g(\frac12)\), and by \eqref{eq:gprime} \(\varepsilon_N\to\frac\kappa2g'(0)\). Since \(v=\frac{\pi\kappa}2\), \eqref{eq:compare} is the claim.
\end{proof}

By \eqref{eq:energy} and \(D-\tanh D\le\frac13D^3\) we have in the limit
\begin{equation}\label{eq:cubic}
 0\le vD-\varepsilon\le\tfrac v3D^3 .
\end{equation}

\section{One spin between rows}\label{sec:onespin}

From now on let \(0\le\lambda\le\frac\pi3\). Let \(\Tq=\Tq_N=(2\cos\frac\lambda2)^N\,T(\frac12)\). This is the row matrix for the weights
\begin{equation}\label{eq:isoweights}
 a=b=1,\qquad c=2\cos\tfrac\lambda2\in[\sqrt3,2],
\end{equation}
which are the weights in \cite{PeiT,PeiS,PeiH,PeiJ}. It is real and symmetric. Let \(\norm_N=\nrm{\Tq_N}\) and
\begin{equation*}
 U=\Tq_N/\norm_N=T(\tfrac12)/\Lambda_0(\tfrac12).
\end{equation*}
By Theorem~\ref{thm:strip} and (F3) one is a simple eigenvalue of \(U\) on the whole space, with the eigenvector \(\Omega\), and all other eigenvalues are smaller in modulus.

\begin{proposition}\label{prop:norm}
Let \(0\le\lambda\le\frac\pi3\). There are \(C\) and \(s_0\) such that for all integers \(s\ge s_0\), all even \(N\ge4s\) and all sites \(x\) of the ring
\begin{equation}\label{eq:normbound}
 \nrm{U^sS^\pm_xU^s}\le C\,t(s)^{1/2} .
\end{equation}
If \(\lambda>0\), then also \(\nrm{U^sS^z_xU^s}\le C\,t(s)^{1/2}\).
\end{proposition}

\paragraph{Split edges.} A split edge is an edge whose two halves carry opposite arrows. It is a source, with the charge \(+1\), if both halves point away from its midpoint, and a sink, with the charge \(-1\), if both point towards it. It has the weight one. Between two rows the operator \(S^+_x\) is a source and \(S^-_x\) is a sink on the vertical edge in the column \(x\). We say that the charges on a loop alternate if sources and sinks alternate along the loop.

\paragraph{Partition functions.} Let \(Z_{w,h}=\Tr\Tq_w^h\) be the partition function of the torus with \(w\) columns and \(h\) rows. By \cite[Theorem~1]{PeiT} for \(\lambda>0\) and \cite[Theorem~7(a)]{PeiH} for \(\lambda=0\) there is a number \(f\) such that \(\ee^{-fwh}Z_{w,h}\) converges to a finite positive limit if \(w,h\) are even, tend to infinity and \(h/w\) converges in \((0,\infty)\). So \(Z_{w,w}\le C\ee^{fw^2}\) for all even \(w\). Conversely
\begin{equation}\label{eq:Zlow}
 Z_{w,h}\ge\ee^{fwh}\qquad\text{for all even }w,h .
\end{equation}
Indeed \(Z_{w,2h}=\Tr\Tq_w^{2h}\le(\Tr\Tq_w^h)^2=Z_{w,h}^2\) for even \(h\), and the same holds in the other direction, because the weights are invariant under a quarter turn. So \((wh)^{-1}\log Z_{w,h}\) does not increase if both sides are doubled, and its limit under repeated doubling is \(f\). Since \(\norm_w^w\le Z_{w,w}\) and \(Z_{w,h}\le2^w\norm_w^h\), we get for even \(w\)
\begin{equation}\label{eq:norms}
 \ee^{fw}\le\norm_w\le\ee^{fw+C/w} .
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.52,>=Stealth]
\fill[ink!8] (1.4,0) rectangle (3.4,8);
\draw[thick] (0,0) rectangle (8,8);
\draw[ink,thick] (1.4,0)--(1.4,8) (3.4,0)--(3.4,8);
\foreach \y/\c in {1/pluscol,3/minuscol,5/pluscol,7/minuscol} \fill[\c] (1.9,\y) circle (3.4pt);
\foreach \y in {2,4,6} \draw[gray,densely dotted] (0,\y)--(8,\y);
\draw[<->] (1.4,-0.35)--(3.4,-0.35) node[midway,below]{\small\(\ell\)};
\draw[<->] (3.4,-0.35)--(8,-0.35) node[midway,below]{\small\(N-\ell\)};
\draw[<->] (8.35,2)--(8.35,4) node[midway,right]{\small\(\ell\)};
\node[above] at (4,8.05) {\small \(N\) columns, \(2\ell n\) rows, \(2n\) marks};
\begin{scope}[xshift=12.6cm,yshift=2cm]
\fill[ink!8] (0,0) rectangle (2,4);
\draw[thick] (0,0) rectangle (4,4);
\draw[ink,thick] (2,0)--(2,4);
\draw[gray,densely dotted] (0,2)--(4,2);
\fill[pluscol] (0.5,1) circle (3.4pt) (3.5,3) circle (3.4pt);
\fill[minuscol] (3.5,1) circle (3.4pt) (0.5,3) circle (3.4pt);
\draw[<->] (0,-0.35)--(2,-0.35) node[midway,below]{\small\(\ell\)};
\draw[<->] (2,-0.35)--(4,-0.35) node[midway,below]{\small\(\ell\)};
\draw[<->] (4.35,0)--(4.35,4) node[midway,right]{\small\(2\ell\)};
\node[above] at (2,4.05) {\small four marks};
\end{scope}
\end{tikzpicture}
\caption{The proof of Proposition~\ref{prop:norm}, \(\ell=2s\). The marks are the insertions \(A\) and \(A^{\mathrm t}\), in two colours. The strip of \(\ell\) columns with the marks is joined with its mirror image, and then the inequality for the trace leaves \(2\ell\) rows.}
\label{fig:marks}
\end{figure}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:norm}}]
Let \(A\) be \(S^+_x\), \(S^-_x\) or \(S^z_x\), and let \(Y=U^sAU^s\) and \(\ell=2s\). These matrices are real. For every integer \(n\ge1\)
\begin{equation}\label{eq:trace}
 \nrm Y^{2n}\le\Tr(Y^{\mathrm t}Y)^n=\norm_N^{-2\ell n}\,\Tr\bigl(A^{\mathrm t}\Tq^\ell A\Tq^\ell\bigr)^n .
\end{equation}
The last trace is the partition function \(Z_{N,2\ell n}(\mathcal M)\) of the torus with \(N\) columns and \(2\ell n\) rows and with \(2n\) insertions \(A,A^{\mathrm t},A,\dots\) on vertical edges of the column \(x\), at equal distances \(\ell\) (Figure~\ref{fig:marks}).

\emph{Columns.} We cut the torus along two vertical lines into a strip of \(\ell\) columns, which contains the column \(x\) as its column number \(j=\lceil\ell/4\rceil\), and a strip of \(N-\ell\ge\ell\) columns without insertions. Let \(\mathsf X\) and \(\mathsf X'\) be the matrices of the two strips, indexed by the horizontal arrows on the cuts. Then \(Z_{N,2\ell n}(\mathcal M)=\Tr\mathsf X\mathsf X'\le\nrm{\mathsf X}_\HS\nrm{\mathsf X'}_\HS\). The transpose of \(\mathsf X\) is the matrix of the strip that is reflected in a vertical line and in which all arrows are then reversed. This preserves the arrows on the cuts. It preserves the weights because \(a=b\). It turns \(S^\pm\) into \(S^\mp\) and \(S^z\) into \(-S^z\), and the number \(2n\) of signs is even. So
\begin{equation}\label{eq:columns}
 Z_{N,2\ell n}(\mathcal M)\le Z_{2\ell,2\ell n}(\mathcal M\cup\mathcal M^*)^{1/2}\,Z_{2(N-\ell),2\ell n}^{1/2},
\end{equation}
where \(\mathcal M^*\) consists of the reflected insertions in the column \(2\ell+1-j\).

\emph{Rows.} On the ring of \(2\ell\) sites let \(A'\) be the product of the insertion \(A\) at the site \(j\) and of \(A^{\mathrm t}\) at the site \(2\ell+1-j\), and \(W=\Tq_{2\ell}^sA'\Tq_{2\ell}^s\). Then, since \(W^{\mathrm t}W\ge0\),
\begin{equation}\label{eq:rows}
 Z_{2\ell,2\ell n}(\mathcal M\cup\mathcal M^*)=\Tr(W^{\mathrm t}W)^n\le(\Tr W^{\mathrm t}W)^n=Z_{2\ell,2\ell}(\mathcal M_4)^n .
\end{equation}
Here \(\mathcal M_4\) consists of four insertions on the torus with \(2\ell\) columns and \(2\ell\) rows, in the columns \(j\) and \(2\ell+1-j\) and at two heights that differ by \(\ell\).

\emph{The limit \(n\to\infty\).} We insert \eqref{eq:columns} and \eqref{eq:rows} into \eqref{eq:trace} and take the \(n\)-th root. As \((Z_{w,2\ell n})^{1/n}\to\norm_w^{2\ell}\) for \(n\to\infty\), we get
\begin{equation}\label{eq:finite}
 \nrm Y^2\le Z_{2\ell,2\ell}(\mathcal M_4)^{1/2}\ \norm_{2(N-\ell)}^{\ell}\ \norm_N^{-2\ell} .
\end{equation}
By \eqref{eq:norms} the product of the last two factors is at most \(\exp\bigl(2f\ell(N-\ell)+\frac{C\ell}{2(N-\ell)}-2f\ell N\bigr)\le C\ee^{-2f\ell^2}\), and \(Z_{2\ell,2\ell}\le C\ee^{4f\ell^2}\). So
\begin{equation}\label{eq:four}
 \nrm Y^2\le C\,\zeta^{1/2},\qquad\zeta=\frac{Z_{2\ell,2\ell}(\mathcal M_4)}{Z_{2\ell,2\ell}} .
\end{equation}

\emph{Four spin flips.} For \(A=S^\pm_x\) the insertions are split edges, two sources and two sinks. Divided by \(2\ell\), their positions converge for \(s\to\infty\) to \((\pm\frac18,\pm\frac14)\) modulo one, up to a translation. These are four distinct points of the torus. By \cite[Theorem~2]{PeiS} for \(\lambda>0\) and \cite[Theorem~6(a)]{PeiH} for \(\lambda=0\) there are numbers \(F_N\) such that \(F_{2\ell}^{-4}\zeta\) converges to a finite number. By \cite[Theorem~3(b)]{PeiS} and \cite[Theorem~6(c)]{PeiH} the quotient \(t(s)/F_{2\ell}^2\) converges to a positive number, because \(s/(2\ell)=\frac14\) and \(t(s)\) is the correlation of a source and a sink in one row at distance \(s\) in the plane, which is denoted by \(\beta(s)\) there (see \cite[Lemma~8.1]{PeiJ} for \(\lambda>0\) and \cite[Lemma~2.3]{PeiH} for \(\lambda=0\)). So \(\zeta\le C\,t(s)^2\), and \eqref{eq:four} gives \eqref{eq:normbound}.

\emph{Four operators \(S^z\).} Let \(\lambda>0\), so \(c<2\). By the proof of \cite[Lemma~3.1]{PeiS} the arrows can be generated as follows. One chooses for each vertex a pairing of its four edges, which decomposes the edges into closed loops, with a certain law \(\PP^\circ\), and then orients the loops independently and uniformly. If \(S\) is a set of split edges with charges, then the quotient of the partition function with these split edges and of the one without is
\begin{equation*}
 \zeta(S)=\EE^\circ\Bigl[\prod_{\text{loops}}\{1,\tfrac12\text{ or }0\}\Bigr],
\end{equation*}
with the factor \(1\) for a loop without split edges, \(\frac12\) for a loop on which there are split edges and their charges alternate, and \(0\) for the other loops. Now consider the four edges of \(\mathcal M_4\). Given the loops, the expectation of the product of the four arrows is zero if some loop contains an odd number of these edges, and otherwise it is \(\pm1\). In the second case the four edges lie on one loop or in two pairs on two loops. Then there is a choice \(\sigma\) of two positive and two negative charges on them that alternates along the loops, and the product of the factors is at least \(\frac14\). So \(\abs\zeta\le\sum_\sigma4\,\zeta(S^\sigma)\), where \(\sigma\) runs over the six neutral choices of charges. For each of them \(\zeta(S^\sigma)\le C\,t(s)^2\) as before.
\end{proof}

\section{Correlations of the row matrix and the infinite chain}\label{sec:inputs}

\subsection{Correlations at \texorpdfstring{\(a=b\)}{a=b}}\label{ssec:iso}

For \(I\), \(J\), \(\sigma\) and \(\zeta\) as in Theorem~\ref{thm:mixed} let \(\cC(\zeta)\) be the right side of \eqref{eq:mixed}, and \(\cC(\zeta)=0\) if \(\sum_{i\in I}\sigma_i\ne0\). For \(J=\emptyset\) this is the right side of \eqref{eq:flips}. Let
\begin{equation}\label{eq:units}
 \nu_i=t(R)^{1/2}\ \text{ for }i\in I,\qquad\nu_i=t_z(R)^{1/2}\ \text{ for }i\in J
\end{equation}
(for large \(R\), so that \(t_z(R)>0\)), and let \(\epsilon_i=1\) for \(i\in I\) and \(\epsilon_i=(-1)^{x_i}\) for \(i\in J\).

\begin{proposition}\label{prop:iso}
Let \(0\le\lambda\le\frac\pi3\), and \(J=\emptyset\) if \(\lambda=0\). Let \(A_1,\dots,A_p\) and \(x_i\) be as in Theorem~\textup{\ref{thm:mixed}}, without the condition \eqref{eq:mcond}. Let \(m_1,\dots,m_{p-1}\) be even positive integers with \(m_k/R\to r_k>0\), and \(\zeta_i=z_i+\ii(r_1+\dots+r_{i-1})\). Then for each \(R\) the limit
\begin{equation*}
 \cC^\circ(R)=\lim_{N\to\infty}\langle\Omega,A_1U^{m_1}A_2\cdots U^{m_{p-1}}A_p\,\Omega\rangle
\end{equation*}
exists, and \(\prod_i\epsilon_i\nu_i^{-1}\ \cC^\circ(R)\to\cC(\zeta)\) as \(R\to\infty\).
\end{proposition}

\begin{proof}
If \(\sum_I\sigma_i\ne0\), everything is zero, because \(U\) preserves \(\sum_jS^z_j\). Let \(\sum_I\sigma_i=0\).

\emph{The limit \(N\to\infty\).} In a product of row matrices the factors on the left belong to the upper rows. Let \(Y_p=0\) and \(Y_i=m_i+\dots+m_{p-1}\), and let \(e_i\) be the vertical edge above the vertex \((x_i,Y_i)\). For even \(N\) and \(M\) the quotient of \(\Tr\bigl(\Tq^{M-Y_1}A_1\Tq^{m_1}A_2\cdots\Tq^{m_{p-1}}A_p\bigr)\) and \(\Tr\Tq^M\) is the correlation \(\zeta_{N,M}(S;X)\) of the split edges \(S=\{(e_i,\sigma_i)\}_{i\in I}\) and the function \(X=\prod_{i\in J}S^z(e_i)\) of the other arrows, where \(S^z(e)=\pm\frac12\) for an up or down arrow. For \(M\to\infty\) it converges to \(\langle\Omega,A_1U^{m_1}\cdots A_p\Omega\rangle\), because one is a simple eigenvalue of \(U\) and all others are smaller in modulus. By \cite[Proposition~2.1]{PeiJ} for \(\lambda>0\) and \cite[Theorem~6(b)]{PeiH} for \(\lambda=0\) the correlation \(\zeta_{N,M}(S;X)\) converges to a limit \(\zpl(S;X)\) in the plane if \(N,M\to\infty\) in any way. So the iterated limit exists and has the same value, \(\cC^\circ(R)=\zpl(S;X)\).

\emph{Spin flips.} Let \(J=\emptyset\). The points \((x_i,Y_i)/R\) converge to distinct points. They are, up to a translation, the complex conjugates of the \(\zeta_i\), and the distances are the same. So the claim is \cite[Theorem~3(c)]{PeiS} for \(\lambda>0\) and \cite[Theorem~6(d)]{PeiH} for \(\lambda=0\).

\emph{With \(S^z\).} Let \(\lambda>0\) and \(\eta=\tan\frac\lambda2\). For a vertex \(v\) let \(U_\pm(v)\) be the electric fields of \cite{PeiJ}, which are functions of the four arrows at \(v\), and let \(F_v\) be the number of up arrows minus the number of down arrows on the two vertical edges at \(v\). For the vertical edge \(e\) above the vertex \(v=(x,Y)\) with even \(Y\)
\begin{equation}\label{eq:Szdec}
 (-1)^x\,S^z(e)=\frac{U_+(v)-U_-(v)}{4\ii\eta}+\frac{(-1)^x}4F_v .
\end{equation}
For \(Y=0\) this is \cite[Lemma~8.2]{PeiJ}, and a translation by an even number of rows preserves the colouring of the faces that enters the definition of \(U_\pm\). We insert \eqref{eq:Szdec} for all \(i\in J\) and expand. Let \(n(R)>0\) be the unit of the electric fields in \cite{PeiJ}, which satisfies \(n(R)=R^{-K+o(1)}\), because \(t_z(R)/n(R)^2\) converges to a positive number by \cite[Theorem~4(a)]{PeiJ}. By \cite[Proposition~8.4]{PeiJ} a term with \(j\ge1\) factors \(F_v\) is at most \(C\,t(R)^{\abs I/2}n(R)^{m-j}R^{-j}\) in modulus. Divided by \(t(R)^{\abs I/2}n(R)^m\) it tends to zero, because \(R\,n(R)=R^{1-K+o(1)}\) and \(K\le\frac34\). The other terms are
\begin{equation*}
 (4\ii\eta)^{-m}\sum_{s\in\{\pm1\}^J}\ \prod_{a\in J}s_a\ \zpl\Bigl(S;\prod_{a\in J}U_{s_a}(v_a)\Bigr).
\end{equation*}
By \cite[Theorem~1]{PeiJ} the terms with \(\sum s_a\ne0\), divided by \(t(R)^{\abs I/2}n(R)^m\), tend to zero, and the others converge to the products in the sum in \eqref{eq:mixed}, evaluated at the points \((x_i,Y_i)/R\). If \(\sum s_a=0\), then \(\prod s_a=(-1)^{m/2}\) and \((4\ii\eta)^{-m}\prod s_a=(4\eta)^{-m}\). By \cite[Theorem~4(a)]{PeiJ} \(t_z(R)/n(R)^2\to1/(8\eta^2)\), so \(n(R)^mt_z(R)^{-m/2}(4\eta)^{-m}\to2^{-m/2}\). This gives \(\cC\) at the complex conjugate points, up to a translation. The value is the same, because the sum over \(s\) is invariant under \(s\to-s\).
\end{proof}

\subsection{The infinite chain}\label{ssec:infinite}

\begin{proposition}\label{prop:infinite}
Let \(0\le\lambda\le\frac\pi3\). For local operators \(A\) the limit \(\langle A\rangle=\lim_N\langle A\rangle_N\) exists. Let \(\pi\) be the representation of the algebra of local operators that belongs to this state, let \(\Omega_\infty\) be its cyclic vector, and let \(\cH\) be the generator of the time evolution of the infinite chain in this representation, with \(\cH\Omega_\infty=0\). Then \(\cH\ge0\), and for all local \(A_1,\dots,A_p\) and \(T_1,\dots,T_{p-1}\ge0\) the limit in \eqref{eq:corr} exists and is equal to
\begin{equation*}
 \langle\Omega_\infty,\pi(A_1)\,\ee^{-T_1\cH}\pi(A_2)\cdots\ee^{-T_{p-1}\cH}\pi(A_p)\,\Omega_\infty\rangle .
\end{equation*}
\end{proposition}

For \(0\le\Delta'\le1\) the existence of the limits was proved by Ryan \cite[Theorem~1.1]{Ryan} in another way. We give a short argument for completeness.

\begin{proof}
A local operator is a linear combination of products of operators \(S^\pm\) at different sites and of a function of \(S^z\) at other sites. For these the limit exists by \cite[Lemma~8.1 and Proposition~2.1]{PeiJ} and \cite[Lemma~2.3 and Theorem~6(b)]{PeiH}. Let \(\tau^N_s(A)=\ee^{\ii sH_N}A\,\ee^{-\ii sH_N}\). For local \(A\) and \(s\in\R\) it converges in norm to the time evolution \(\tau_s(A)\) of the infinite chain, if the ring of \(N\) sites is identified with the interval \([-\frac N2,\frac N2)\), see \cite{LR} and \cite[Section~6.2]{BR}. So the limit state is invariant under \(\tau\), and the generator \(\cH\) exists. For real \(s_1,\dots,s_{p-1}\) let
\begin{equation*}
 f_N(s)=\bigl\langle A_1\ee^{\ii s_1\cH_N}A_2\cdots\ee^{\ii s_{p-1}\cH_N}A_p\bigr\rangle_N=\bigl\langle A_1\,\tau^N_{s_1}(A_2)\,\tau^N_{s_1+s_2}(A_3)\cdots\tau^N_{s_1+\dots+s_{p-1}}(A_p)\bigr\rangle_N .
\end{equation*}
As \(N\to\infty\) it converges to \(f(s)=\langle\Omega_\infty,\pi(A_1)\ee^{\ii s_1\cH}\pi(A_2)\cdots\pi(A_p)\Omega_\infty\rangle\) for every \(s\). For \(p=2\) and \(A_1=A_2^*\) this says that the Fourier transforms of the spectral measures of \(\cH_N\) converge pointwise to that of \(\cH\). So the measures converge weakly, and \(\cH\ge0\). The function \(f_N\) extends to a continuous function on \(\operatorname{Im}s_k\ge0\) that is analytic in each variable in the open half plane and bounded by \(\prod\nrm{A_i}\), and so does \(f\). So if all \(T_k>0\), their values at \(s_k=\ii T_k\) are the integrals of \(f_N\) and \(f\) over \(\R^{p-1}\) against the product of the Poisson kernels \(T_k/(\pi(T_k^2+s_k^2))\). The convergence follows by dominated convergence. If some \(T_k\) are zero, we use the Poisson kernel only in the other variables.
\end{proof}

\section{Proof of Theorems~\ref{thm:flips} and~\ref{thm:mixed}}\label{sec:proof}

We prove both theorems together. In Theorem~\ref{thm:flips} let \(J=\emptyset\), so \(m=m'=0\). If \(\sum_I\sigma_i\ne0\), the correlation is zero, because the ground state and \(\cH_N\) preserve \(\sum_jS^z_j\). Let \(\sum_I\sigma_i=0\). By \eqref{eq:gauge} and Proposition~\ref{prop:infinite} it is enough to show that
\begin{equation}\label{eq:goal}
 \lim_{R\to\infty}\limsup_{N\to\infty}\Bigl|\prod_i\epsilon_i\nu_i^{-1}\,\bigl\langle\Omega,A_1\ee^{-T_1\widetilde\cH}A_2\cdots\ee^{-T_{p-1}\widetilde\cH}A_p\,\Omega\bigr\rangle-\cC(\zeta)\Bigr|=0 .
\end{equation}
The constants \(C,c>0\) below do not depend on \(R\) and \(N\), and \(R\) is large.

\paragraph{Notation.} By (F2) and Section~\ref{ssec:ham} there is an orthonormal basis of common eigenvectors of all \(T(u)\), and it consists of eigenvectors of \(U\) and of \(\widetilde\cH\). In this section a common eigenvector is an element of this basis. The norm of a function of \(U\) and \(\widetilde\cH\) is attained at one of them. Let \(D=-\log\abs U\ge0\), with the value \(\infty\) on the kernel of \(U\). For even \(m\ge2\) we have \(U^m=\ee^{-mD}\). Let
\begin{equation}\label{eq:s}
 \delta=\tfrac14\,v\tanh(1)\,\min_kt_k,\qquad s=\lfloor\delta R\rfloor,\qquad F=\abs U^s=\ee^{-sD}.
\end{equation}
So \(F^2=U^{2s}\). For \(1\le k<p\) let \(m_k\) be the largest even integer with \(m_k\le vT_k\).

\paragraph{Step 1. Even powers.} Let \(\varrho=\frac12(vT_k-m_k)\in[0,1)\) and \(y=\ee^{-2D}\in[0,1]\). By the binomial series
\begin{equation*}
 y^\varrho=\sum_{i=0}^2\binom\varrho i(y-1)^i+\mathrm{rem},\qquad\abs{\mathrm{rem}}\le(1-y)^3\sum_{i\ge3}\Bigl|\binom\varrho i\Bigr|\le(1-y)^3\le8D^3 .
\end{equation*}
The sum of the \(\abs{\binom\varrho i}\) over \(i\ge1\) is at most one, because for \(0<\varrho<1\) all numbers \((-1)^i\binom\varrho i\) with \(i\ge1\) are negative and their sum is \(-1\). We write the quadratic polynomial as \(c_0+c_1y+c_2y^2\), with \(c_i=c_i(\varrho)\) bounded and \(c_0+c_1+c_2=1\), and put
\begin{equation}\label{eq:Pk}
 P_k=\sum_{i=0}^2c_i\,U^{m_k+2i}.\qquad\text{Then }\bigl|\ee^{-vT_kD}-P_k\bigr|\le8D^3\,\ee^{-m_kD}
\end{equation}
on each common eigenvector.

\paragraph{Step 2. One gap.} We write \(\one_{D\le1}\) and \(\one_{D>1}\) for the spectral projections of \(D\), and
\begin{equation*}
 \ee^{-T_k\widetilde\cH}=P_k+FB_kF+G_k,\qquad B_k=\one_{D\le1}\bigl(\ee^{-T_k\widetilde\cH}-P_k\bigr)\ee^{2sD},\quad G_k=\one_{D>1}\bigl(\ee^{-T_k\widetilde\cH}-P_k\bigr).
\end{equation*}
We claim that
\begin{equation}\label{eq:BG}
 \limsup_{N\to\infty}\nrm{B_k}\le C\,R^{-2},\qquad\limsup_{N\to\infty}\nrm{G_k}\le C\,\ee^{-cR}.
\end{equation}
Fix \(R\). For each \(N\) let the norm be attained at a common eigenvector with the numbers \(D_N\) and \(\varepsilon_N\), and pass to a subsequence along which the norms tend to the upper limit and \(D_N\to D\), \(\varepsilon_N\to\varepsilon\) in \([0,\infty]\). By Theorem~\ref{thm:energy} \(v\tanh D\le\varepsilon\le vD\).

For \(B_k\) we have \(D\le1\), so \(\varepsilon\ge v\tanh D\ge v\tanh(1)D\), because \(\tanh\) is concave on \([0,1]\). By \eqref{eq:cubic}
\begin{equation*}
 \bigl|\ee^{-T_k\varepsilon}-\ee^{-vT_kD}\bigr|\le T_k(vD-\varepsilon)\,\ee^{-T_k\varepsilon}\le\tfrac v3T_kD^3\,\ee^{-v\tanh(1)T_kD} .
\end{equation*}
By \eqref{eq:s} \(2s\le\frac12v\tanh(1)\min_jt_j\,R\). So for large \(R\) both \(v\tanh(1)T_k-2s\) and \(m_k-2s\) are at least \(cR\). Together with \eqref{eq:Pk}, the upper limit of \(\nrm{B_k}\) is at most \(\sup_{0\le D\le1}C(R+1)D^3\ee^{-cRD}\le CR^{-2}\).

For \(G_k\) we have \(D\ge1\), so \(\varepsilon\ge v\tanh1\) and \(\ee^{-T_k\varepsilon}\le\ee^{-cR}\). Also \(\abs{P_k}\le C\ee^{-m_kD}\le C\ee^{-cR}\). This proves \eqref{eq:BG}.

\paragraph{Step 3. The expansion.} We insert the decomposition of Step 2 into every gap of \(\langle\Omega,A_1\ee^{-T_1\widetilde\cH}\cdots A_p\Omega\rangle\) and expand into \(3^{p-1}\) terms. All operators \(A_i\), \(P_k\), \(F\), \(B_k\) and \(G_k\) have norms that are bounded for fixed large \(R\) and large \(N\) by a constant that does not depend on \(R\).

\emph{Only \(P_k\).} This term is a linear combination of correlations \(\langle\Omega,A_1U^{m_1+2i_1}A_2\cdots U^{m_{p-1}+2i_{p-1}}A_p\Omega\rangle\) with \(i_k\in\{0,1,2\}\). The coefficients \(\prod_kc_{i_k}\) are bounded and their sum is one. The exponents are even, and divided by \(R\) they converge to \(vt_k\). So by Proposition~\ref{prop:iso} the contribution to \eqref{eq:goal} is \(\cC(\zeta)+o(1)\).

\emph{At least one \(G_k\).} By \eqref{eq:BG} the upper limit of such a term for \(N\to\infty\) is at most \(C\ee^{-cR}\). As \(\prod\nu_i\) is at least a negative power of \(R\), the contribution tends to zero.

\emph{No \(G_k\), at least one \(B_k\).} Let \(k=a\) be the first and \(k=b\ge a\) the last gap with a factor \(FB_kF\). The term has the form
\begin{equation*}
 \langle\xi,\ B_a\,\bigl(FA_{a+1}\cdots A_bF\bigr)B_b\ \chi\rangle\ \text{ for }a<b,\qquad\langle\xi,B_a\chi\rangle\ \text{ for }a=b,
\end{equation*}
\begin{equation*}
 \xi=FA_a^*P_{a-1}A_{a-1}^*\cdots P_1A_1^*\Omega,\qquad\chi=FA_{b+1}P_{b+1}A_{b+2}\cdots P_{p-1}A_p\Omega .
\end{equation*}
Since \(F^2=U^{2s}\),
\begin{equation*}
 \nrm\chi^2=\langle\Omega,A_p^*P_{p-1}\cdots P_{b+1}A_{b+1}^*\,U^{2s}A_{b+1}P_{b+1}\cdots P_{p-1}A_p\Omega\rangle
\end{equation*}
is a bounded linear combination of correlations of \(2(p-b)\) spins as in Proposition~\ref{prop:iso}, with even exponents that are all of order \(R\). So \(\limsup_N\nrm\chi^2\le C\prod_{i>b}\nu_i^2\), and similarly \(\limsup_N\nrm\xi^2\le C\prod_{i\le a}\nu_i^2\).

If \(a=b\), the term is at most \(CR^{-2}\prod_i\nu_i\) for large \(N\), up to an error that tends to zero for \(N\to\infty\). Its contribution to \eqref{eq:goal} tends to zero.

Let \(a<b\). For \(a<k<b\) the gap \(k\) contains \(FB_kF\) or \(P_k\). In the second case \(P_k=F\,Q_kF\) with \(Q_k=\sum_ic_iU^{m_k+2i-2s}\), which is possible because \(m_k-2s>0\), and \(\nrm{Q_k}\le C\). So each \(A_i\) with \(a<i\le b\) stands between two factors \(F\), and
\begin{equation*}
 \bigl|\langle\xi,\cdots\chi\rangle\bigr|\le C\,\nrm\xi\,\nrm{B_a}\,\nrm{B_b}\,\nrm\chi\prod_{a<i\le b}\nrm{FA_iF}.
\end{equation*}
We have \(F=U^s\sgn(U)^s\), so \(\nrm{FA_iF}\le\nrm{U^sA_iU^s}\), and by Proposition~\ref{prop:norm} this is at most \(C\,t(s)^{1/2}\le C\,t(R)^{1/2}\) for \(N\ge4s\). For \(i\in I\) this is \(C\nu_i\). For \(i\in J\) it is \(C\nu_iR^{K-\frac\alpha2+o(1)}\), where \(\frac\alpha2=\frac1{4K}\). The indices \(i\) with \(a<i\le b\) satisfy \(1<i<p\), so at most \(m'\) of them are in \(J\). With \eqref{eq:BG} the contribution to \eqref{eq:goal} is at most
\begin{equation*}
 C\,R^{-4+m'(K-\frac1{4K})+o(1)},
\end{equation*}
and it tends to zero by \eqref{eq:mcond}. This proves \eqref{eq:goal}, and Theorems~\ref{thm:flips} and~\ref{thm:mixed}.\qed

\section{Proof of the corollaries}\label{sec:cor}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:spectral}}]
(a) Let \(g(T)=\int\ee^{-TE}\,\dd\mu(E)\) for real \(T\ge0\). For \(T\to\infty\) let \(R=\lfloor T\rfloor\), and let \(\rho>0\) be fixed. By Theorem~\ref{thm:flips} with \(p=2\), \(x_1=x_2=0\), \(T_1=\rho T\) and \(t_1=\rho\) we have \(g(\rho T)/t(\lfloor T\rfloor)\to(v\rho)^{-\alpha}\). Indeed, the theorem is stated for one \(T_1\) for each integer \(R\). If the convergence failed for real \(T\), it would fail along a sequence of values \(T\) with different integer parts. With \(\rho=1\) this gives \(g(T)/t(\lfloor T\rfloor)\to v^{-\alpha}\), and the quotient gives \(g(\rho T)/g(T)\to\rho^{-\alpha}\) for every \(\rho>0\). So the continuous function \(g\) is regularly varying at infinity with the index \(-\alpha\). By Karamata's Tauberian theorem \cite[Section~1.7]{BGT}
\begin{equation*}
 \mu([0,E])\sim\frac{g(1/E)}{\Gamma(1+\alpha)}\sim\frac{v^{-\alpha}\,t(\lfloor1/E\rfloor)}{\Gamma(1+\alpha)}\qquad(E\downarrow0).
\end{equation*}
At \(\Delta'=\frac12\) we have \(\alpha=\frac23\), \(v=\frac{3\sqrt3}4\), and \(r^{2/3}t(r)\to A\) by \cite[Theorem~4]{PeiS}.

(b) The same argument applies with Theorem~\ref{thm:mixed} for \(p=m=2\) and \(m'=0\). The right side of \eqref{eq:mixed} for \(t_1=\rho\) is then \(2^{-1}\cdot2\,\abs{\zeta_1-\zeta_2}^{-2K}=(v\rho)^{-2K}\).
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:plane}}]
At \(\Delta'=1\) the Hamiltonian \(H_N\) commutes with the rotations \(g^{\otimes N}\), \(g\in\mathrm{SU}(2)\), and the unique ground state is invariant under them up to a factor. So the correlation does not change if we rotate all vectors \(\ab_i\) such that \(\eb\) and \(\eb'\) become the first two unit vectors. Then \(\ab_i\cdot\Sb_x=\frac12(a_i^-S^+_x+a_i^+S^-_x)\). We expand the product, apply Theorem~\ref{thm:flips} to each term, and replace \(\sigma\) by \(-\sigma\) in the sum.
\end{proof}

\paragraph{A check on small rings.} For \(\Delta'=\frac12\) we computed \(\langle S^-_0\ee^{-T\cH_N}S^+_0\rangle_N\) for \(N=16\) by exact diagonalization, and compared it with \(A\bigl(\frac N\pi\sinh\frac{\pi vT}N\bigr)^{-2/3}\). This is the form that conformal invariance predicts on a ring, and it agrees with Theorem~\ref{thm:flips} for \(N\to\infty\). For \(T=2,3,4,6\) the quotients are \(1.084\), \(1.050\), \(1.029\) and \(1.011\). The proofs do not use it.

\bigskip
\noindent\textbf{Use of AI.} Anthropic's Claude developed the proofs, checked the inputs described in Section~\ref{ssec:inputs}, searched the literature, did the numerical check and prepared the manuscript under the author's direction. Separate instances of Claude, which took no part in the writing, reviewed the proofs. These checks are not a substitute for review by a human referee. No human referee has checked this paper.

\end{document}